\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\ex}{ex}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\sets}[2]{\binom{#1}{#2}}
\newcommand{\eps}{\varepsilon}
\title{Quantitative Tur\'an bounds for grouped incidence graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(L\) be a fixed nonempty linear \(t\)-uniform hypergraph, where
\(t\ge 2\). Replace each vertex of \(L\) by \(s\) vertices and each
hyperedge by \(m\) vertices, joining the corresponding groups completely
at each incidence. Write \(H\) for the resulting graph and put \(r=st\).
We prove that \(\ex(n,H)\) is at most \(Cn^{2-1/r}\) times
\(\exp(-c\sqrt{\log n})\) for \(1\le m\le r-2\), and times
\((\log n)^{-c}\) for \(m=r-1\). The embedding can also avoid a
locally bounded collection of forbidden edge pairs. The proof selects a
family of ordered \(s\)-tuples on which the average number of common
witness sets stays large under separate restrictions on the \(t\) tuples.
\end{abstract}


\section{Introduction}

For a graph \(H\), let \(\ex(n,H)\) denote the maximum number of edges in
an \(n\)-vertex graph containing no copy of \(H\). All graphs are finite
and simple, and a copy is an injective edge-preserving map. Conlon and
Lee~\cite[Conjecture~1.2]{CL} conjectured that if a bipartite graph
\(H\) has maximum degree at most \(r\) on one side and contains no
\(K_{r,r}\), then
\[
  \ex(n,H)=O\bigl(n^{2-1/r-\eps}\bigr)
\]
for some \(\eps>0\). Sudakov and Tomon~\cite[Theorem~4]{ST} proved
that \(\ex(n,H)=o(n^{2-1/r})\) under these hypotheses. We give explicit
rates of decay for the ratio \(\ex(n,H)/n^{2-1/r}\) for a family in
which the neighbourhoods on one side may have both repetitions and
large pairwise intersections.

\subsection{The graphs and the bounds}

Write \([q]=\{1,\ldots,q\}\). Let \(L\) be a family of \(h\ge1\)
distinct \(t\)-subsets of \([q]\), where \(t\ge2\). We say that \(L\)
is \emph{linear} if \(|e\cap f|\le1\) for all distinct \(e,f\in L\).
We allow isolated indices in \([q]\). Fix integers \(s\ge1\) and
\(1\le m\le r-1\), where \(r=st\). The \emph{grouped incidence graph}
\(I_s(L,m)\) has vertex classes
\[
  [q]\times[s]\qquad\text{and}\qquad L\times[m].
\]
We call their vertices \emph{bases} and \emph{witnesses}, respectively.
A base \((i,j)\) is adjacent to a witness \((e,\ell)\) exactly when
\(i\in e\). Each witness has degree \(r\), and its neighbourhood
\(e\times[s]\) occurs exactly \(m\) times on the witness side. Since
\(m<r\), the graph contains no \(K_{r,r}\).

\begin{theorem}\label{thm:main}
Let \(L\) be a nonempty linear \(t\)-uniform hypergraph and let \(s,t,r,m\)
be as above. There are constants \(C,c>0\), depending only on the fixed
pattern, such that for every integer \(n\ge3\),
\[
 \ex\bigl(n,I_s(L,m)\bigr)
 \le C n^{2-1/r}
 \begin{cases}
  \exp(-c\sqrt{\log n}) & \text{if }1\le m\le r-2,\\
  (\log n)^{-c} & \text{if }m=r-1.
 \end{cases}
\]
\end{theorem}

All logarithms are natural. For \(s=m=1\), linearity implies that
the incidence graph is \(C_4\)-free, so the qualitative bound
\(\ex(n,H)=o(n^{2-1/r})\) in this case also follows from Conlon,
Janzer and Lee~\cite[Theorem~1.4]{CJL}. When \(r=2\), we have \(s=m=1\) and
\(t=2\), so \(I_s(L,m)\) is the subdivision of a simple graph.
Conlon and Lee~\cite[Theorem~1.3]{CL} proved a fixed power saving in
this case. Another case with a fixed power saving arises when the
\(r\)-uniform hypergraph
\[
 \mathcal{H}=\{e\times[s]:e\in L\}
 \quad\text{on }[q]\times[s]
\]
is \(r\)-partite. Indeed, Sudakov and Tomon~\cite[Theorem~13]{ST}
proved such a bound for the \((r-1)\)-fold subdivision of \(\mathcal{H}\),
from which one obtains \(I_s(L,m)\) by deleting \(r-1-m\) witnesses per
hyperedge. Linearity of \(L\) alone allows nonpartite examples. For
instance, if \(L\) is a triangle and \(s=2\), then every pair of the six
bases belongs to some edge of \(\mathcal{H}\), precluding a partition
into four classes with one vertex of each class in every edge.

\subsection{Avoiding forbidden pairs of edges}

A \emph{conflict relation} on a graph \(G\) is a set of unordered pairs
of distinct edges of \(G\). It has \emph{local bound} \(k\) if, for every
edge \(p\) and every vertex \(v\), at most \(k\) edges incident with \(v\)
conflict with \(p\). A copy is \emph{conflict-free} if no two of its
image edges conflict. Put
\[
 f_m(n)=
 \begin{cases}
  \sqrt{\log n} & \text{if }m\le r-2,\\
  \log\log n & \text{if }m=r-1.
 \end{cases}
\]

\begin{theorem}\label{thm:conflict}
Under the hypotheses of Theorem~\ref{thm:main}, there are constants
\(C,c>0\) depending only on the pattern with the following property.
If \(n\ge3\) and an \(n\)-vertex graph \(G\) has more than
\[
 C n^{2-1/r}\exp(-cf_m(n))
\]
edges, then for every conflict relation on \(G\) of local bound
\(\exp(cf_m(n))\) there is a conflict-free copy of \(I_s(L,m)\) in \(G\).
\end{theorem}

The empty relation gives Theorem~\ref{thm:main}. A second consequence
concerns proper edge-colourings. A copy is rainbow in a colouring if
its edges have pairwise distinct colours.

\begin{corollary}
For \(G,n,c\) as in Theorem~\ref{thm:conflict}, any collection of at
most \(\lfloor\exp(cf_m(n))\rfloor\) proper edge-colourings of \(G\)
admits a single copy of \(I_s(L,m)\) that is rainbow in every colouring
in the collection.
\end{corollary}
\begin{proof}
Declare two edges to conflict if they have the same colour in some
colouring. For each fixed edge and vertex, each colouring contributes
at most one conflicting edge at that vertex.
\end{proof}

For a single proper colouring, Keevash, Mubayi, Sudakov and
Verstra\"ete~\cite[Proposition~1.2]{KMSV} obtained the bound
\(O(n^{2-1/r})\) for all bipartite graphs with degrees at most \(r\)
on one side. Janzer~\cite[Theorem~3.7]{Janzer} used the same local
condition on edge conflicts, together with a condition on vertex
conflicts, for theta graphs. For \(p\) internally disjoint paths of
length \(\ell\) with common endpoints, where \(p,\ell\ge2\), his edge
threshold is \(C(\ell,p,d)n^{1+1/\ell}\) for fixed local bound \(d\).
In Theorem~\ref{thm:conflict} the bound on edge conflicts grows with
\(n\). The patterns include graphs with many vertices of degree greater
than two. For example, taking \(L\) to be a triangle and \(s=m=2\)
gives a \(4\)-regular graph on twelve vertices.

\subsection{Outline of the proof}

We work in a bipartite subgraph and represent each index of \(L\) by an
ordered \(s\)-tuple from one side. For \(t\) such tuples, let \(F\) count
the \(m\)-sets of common neighbours on the other side. We first estimate
the mean of \(F\) when the tuples are sampled from a common family \(U\).
The absence of a conflict-free copy also bounds the moment of order
\(1+1/m\). This estimate involves sets of \(m+1\) witnesses, and loses
a factor depending on the density of \(U\) precisely when \(m+1=r\).

The central step is to pass from an estimate on \(U^t\) to a lower bound
on products \(U_1\times\cdots\times U_t\). We maximise a penalised mean
over families of tuples. Comparing the maximiser \(X\) with the family
obtained by deleting just one tuple controls the contribution of every
tuple in \(X\). Comparing it with larger deletions then gives the desired
bound for all choices of sufficiently large \(U_j\subseteq X\).

To see why separate restrictions arise, fix the tuples outside one
hyperedge \(e\). Every other hyperedge meets \(e\) in at most one index.
Thus the requirement that earlier hyperedges have enough witnesses
restricts the tuples on \(e\) independently, one index at a time. This
product decomposition also occurs in the counting lemma of Kohayakawa,
Nagle, R\"odl and Schacht~\cite[Lemma~10]{KNRS}. We preserve it by
postponing the checks for repeated vertices and conflicts until all
hyperedges have been counted.

\section{Moments of the witness count}

We prove Theorem~\ref{thm:conflict}. Throughout the proof \(H=I_s(L,m)\)
is fixed. All implicit constants may depend on the pattern, and all
asymptotic estimates are uniform in the host and the conflict relation.
We use \(\ll\) for an upper bound up to a constant factor. Expectations
over products of finite sets refer to independent uniform choices in
the respective factors.

\subsection{Reduction to a bipartite graph}

Let \(c>0\) be a fixed constant to be specified in
Section~\ref{sec:selection}. Set
\[
 a=cf_m(n),\qquad k=e^a,\qquad d_0=n^{1-1/r}e^{-2a}.
\]
For now we use only that \(a\to\infty\) and \(a=o(\log n)\). Suppose,
for sufficiently large \(n\), that an \(n\)-vertex graph has more than
\(6n^{2-1/r}e^{-a}\) edges and a conflict relation of local bound \(k\)
for which it contains no conflict-free \(H\).

Select an edge and remove it from consideration together with every
conflicting edge sharing one of its endpoints. Repeat until no edge
remains. Each selection removes at most \(2k+1\le3k\) edges, so the
selected edges number at least \(2nd_0\), and no two incident selected
edges conflict. A uniformly random bipartition retains half of these
edges in expectation. Take a cut retaining at least \(nd_0\) edges and
pad its classes \(A,V\) with isolated vertices to size \(n\) each.
A conflict-free copy in the padded graph would give one in the original
graph. Indeed, all nonisolated vertices of the copy already lie in the
original graph, and \(n\ge sq+mh\) leaves enough unused vertices there
for its isolates. We retain the induced conflict relation on the remaining
edges. All subsequent edge deletions preserve both the absence of a
conflict-free \(H\) and the absence of conflicts between incident edges.

\subsection{A bound for restricted families}

Write \(\Omega=A^s\), allowing repeated coordinates. For a list of \(t\)
groups in \(\Omega\), let \(u\) be the number of common neighbours in
\(V\) of all \(r\) entries, and set \(F_j=\binom{u}{j}\), with value zero
if \(u<j\). For \(T\subseteq V\), let \(N(T)\subseteq A\) be its common
neighbourhood and \(d_T=|N(T)|\). For nonempty \(U\subseteq\Omega\) put
\[
 w_U=\log\frac{n^s}{|U|},\qquad U_T=U\cap N(T)^s,\qquad
 \phi_U(T)=\frac{|U_T|}{|U|}.
\]
We write \(\sets{V}{j}\) for the family of \(j\)-subsets of \(V\).
A sum over \(|T|=j\) ranges over this family. Each \(T\) contributes
to \(F_j\) exactly when all the groups lie in \(N(T)^s\). Consequently
\begin{equation}\label{eq:identity}
 D_j(U):=\E_{U^t} F_j=\sum_{|T|=j}\phi_U(T)^t.
\end{equation}

\begin{lemma}\label{lem:restricted}
For \(1\le j\le r\) and every nonempty \(U\subseteq\Omega\),
\begin{align}
 S_j:=\sum_{|T|=j}d_T^r &\ll e^{ra}n^r,\label{eq:moment}\\
 D_j(U)&\ll e^{ra}\bigl(1+e^{tw_U}n^{-1+j/r}\bigr).
 \label{eq:restricted}
\end{align}
Both bounds hold also with the roles of \(A\) and \(V\) reversed.
\end{lemma}

\begin{proof}
Put \(Q=\binom qt\) and \(M=mh(1+r^2\lceil k\rceil)\). In any list
of \(q\) groups there must be \(t\) positions whose groups either have
a repeated base among their \(r\) entries or have fewer than \(M\)
common neighbours. To see this, suppose otherwise. All \(sq\) entries
are distinct, since the one or two groups containing any pair of
positions extend to a set of \(t\) groups.

We could now choose the \(mh\) witnesses successively. After \(\ell\)
choices there are \(\ell\) used witnesses and \(r\ell\) used edges.
At each of the \(r\) bases of the next witness, each used edge excludes
at most \(k\) candidate edges. Thus at most
\(\ell(1+r^2k)<M\) candidates are excluded by repetition or conflict.
The edges at the new witness cannot conflict with one another, since
they share an endpoint. This would produce a conflict-free \(H\).

For \(T\in\sets{V}{j}\), let \(l_T\) be the number of lists in \(U_T^t\)
with \(u<M\). If \(U_T\ne\varnothing\), choose \(q\) groups independently
and uniformly from \(U_T\). For each fixed \(t\)-set of positions the
induced list is uniform on \(U_T^t\), and prescribing equality of two
entries leaves at most \(d_T^{r-1}\) lists. The union bound therefore gives
\[
 |U_T|^t\le Q\left(l_T+\binom r2 d_T^{r-1}\right),
\]
which also holds if \(U_T=\varnothing\). Each list in \(U^t\) with
\(u<M\) is counted in \(l_T\) for exactly \(\binom uj\le M^j\) sets
\(T\). Summing gives
\begin{equation}\label{eq:union}
 \sum_{|T|=j}|U_T|^t
 \le QM^j|U|^t+Q\binom r2\sum_{|T|=j}d_T^{r-1}.
\end{equation}
By H\"older's inequality,
\begin{equation}\label{eq:holder}
 \sum_{|T|=j}d_T^{r-1}
 \le \binom nj^{1/r}S_j^{1-1/r}
 \le n^{j/r}S_j^{1-1/r}.
\end{equation}

For \(U=\Omega\) the left side of \eqref{eq:union} is \(S_j\), since
\(st=r\). If the first term on the right is at least \(S_j/2\), then
\(S_j\le2QM^jn^r\). Otherwise \(S_j>0\), and division by
\(S_j^{1-1/r}\) using \eqref{eq:holder} gives
\(S_j\le(2Q\binom r2)^r n^j\). As \(M\ll e^a\) and \(j\le r\), this
proves \eqref{eq:moment}. For general \(U\), divide \eqref{eq:union}
by \(|U|^t=n^r e^{-tw_U}\) and use \eqref{eq:holder} and
\eqref{eq:moment} to get
\[
 D_j(U)\le QM^j+O\bigl(e^{(r-1)a+tw_U}n^{-1+j/r}\bigr),
\]
as required. The argument works in either orientation, since a
conflict-free embedding with bases in \(V\) is equally forbidden.
\end{proof}

\subsection{Trimming the degrees}

Put \(\Delta=n^{1-1/(2r)}\) and delete all edges at vertices of degree
greater than \(\Delta\) in either class. Writing \(d_v\) for degrees
before deletion, we obtain from \eqref{eq:moment} with \(j=1\) in
both orientations that
\begin{align*}
 \sum_{v:\, d_v>\Delta}d_v
 &\le \Delta^{1-r}\sum_{v\in A\cup V}d_v^r
 \ll \Delta^{1-r}e^{ra}n^r\\
 &=nd_0\,e^{(r+2)a}n^{-(r-1)/(2r)}
 =o(nd_0).
\end{align*}
Here \(r\ge2\) and \(a=o(\log n)\). Hence at least \(nd_0/2\) edges
remain. From now on all neighbourhoods and counts refer to this
trimmed graph, to which Lemma~\ref{lem:restricted} still applies.

\subsection{The two moments used in the embedding}

Write \(F=F_m\), \(D=D_m\), and put
\[
 \sigma=\ind_{\{m=r-1\}},\qquad
 R=2rm+1,\qquad J=r+1,\qquad \beta=\frac{1}{4rt}.
\]

\begin{lemma}\label{lem:two}
For all sufficiently large \(n\),
\begin{equation}\label{eq:initial}
 D(\Omega)\ge e^{-Ra}.
\end{equation}
Every nonempty \(U\subseteq\Omega\) with \(w_U\le\beta\log n\) satisfies
\begin{equation}\label{eq:two}
 D(U)\le e^{Ja},\qquad
 \E_{U^t} F^{1+1/m}\le e^{Ja+\sigma t w_U}.
\end{equation}
\end{lemma}

\begin{proof}
The vertices in \(A\) of degree at least \(d_0/4\) account for at
least \(nd_0/4\) edges. Since \(d_0\to\infty\), each such degree \(d\)
eventually satisfies \(d\ge2m\), so \(\binom dm\ge d^m/(2^m m!)\).
Counting pairs consisting of a base and \(m\) of its neighbours gives
\[
 \sum_{|T|=m}d_T=\sum_{x\in A}\binom{\deg(x)}m
 \ge \frac{(d_0/4)^{m-1}}{2^m m!}\,\frac{nd_0}{4}
 =\frac{nd_0^m}{8^m m!}.
\]
H\"older's inequality over at most \(n^m\) sets yields
\begin{align*}
 D(\Omega)=\frac{S_m}{n^r}
 &\ge n^{-r-m(r-1)}
       \left(\frac{nd_0^m}{8^m m!}\right)^r\\
 &=(8^m m!)^{-r}e^{-2rma}\ge e^{-Ra}.
\end{align*}
The last step uses \(a\to\infty\).

If \(w_U\le\beta\log n\) and \(j\le r-1\), then
\(e^{tw_U}n^{-1+j/r}\le n^{-3/(4r)}\). Thus \eqref{eq:restricted}
gives \(D_m(U)\ll e^{ra}\) in both cases. Since \(F^{1/m}\le u\),
\[
 F^{1+1/m}\le uF=mF+(m+1)F_{m+1}.
\]
When \(m\le r-2\), the same estimate applies to \(D_{m+1}(U)\).
When \(m=r-1\), \eqref{eq:restricted} instead gives
\(D_r(U)\ll e^{ra+tw_U}\). Taking \(J=r+1\) absorbs all constant
factors for large \(n\).
\end{proof}

\section{Selecting a family of groups}\label{sec:selection}

We want the mean of \(F\) to stay large when each group is drawn from
a different subset of a common family \(X\). The moment cost in
\eqref{eq:two} suggests measuring the size of these subsets on the
scale \(b=a+\sigma w_X\). We first specify how much room the subsequent
counting argument needs on this scale.

Set \(z_0=0\) and define
\begin{equation}\label{eq:recurrence}
 z_{i+1}=(m+1)(R+z_i)+m(J+t)+1
 \qquad(0\le i<h).
\end{equation}
We will maintain a probability of at least \(e^{-z_i b}\) after \(i\)
hyperedges. As the \(z_i\) increase, it suffices to handle subsets of
relative size at least \(e^{-Bb}\) for \(B=z_h+1\). Fix
\[
 \delta=\frac{1}{100tB},\qquad K=\frac{R+J}{\delta},
 \qquad c=\frac{\beta}{K}.
\]
This completes the choice of constants in \(a=cf_m(n)\).

\begin{lemma}\label{lem:product}
There exists a nonempty \(X\subseteq\Omega\) such that, writing
\(w=w_X\) and \(b=a+\sigma w\), we have
\[
 w\le \tfrac{\beta}{2}\log n,\qquad b\to\infty,\qquad b=o(\log n).
\]
For every \(U_1,\ldots,U_t\subseteq X\) with
\(|U_j|\ge e^{-Bb}|X|\) for all \(j\),
\begin{equation}\label{eq:product}
 \E_{U_1\times\cdots\times U_t}F\ge 2^{-t-1}e^{-Ra}.
\end{equation}
The sets \(U_j\) may overlap or coincide.
\end{lemma}

\begin{proof}
\emph{Choice of \(X\).}
Define
\[
 \Psi(v)=\int_0^v\frac{dx}{a+\sigma x}\qquad(v\ge0).
\]
Choose \(X\) maximising \(D(U)\exp(-\delta\Psi(w_U))\) among nonempty
\(U\subseteq\Omega\) with \(w_U\le\beta\log n\). This is a finite
maximisation and \(\Omega\) is admissible. Applying \eqref{eq:initial}
and \eqref{eq:two} of Lemma~\ref{lem:two} gives
\[
 e^{-Ra}\le D(\Omega)\le D(X)e^{-\delta\Psi(w)}
 \le e^{Ja-\delta\Psi(w)}.
\]
It follows that \(D(X)\ge e^{-Ra}\) and \(\Psi(w)\le Ka\).

If \(\sigma=0\), then \(\Psi(w)=w/a\), so
\[
 w\le Ka^2=\frac{\beta^2}{K}\log n\le\frac{\beta}{2}\log n
\]
since \(K\ge2\beta\). Here \(b=a=c\sqrt{\log n}\). If \(\sigma=1\),
then \(\Psi(w)=\log(1+w/a)\), whence
\[
 b=a+w\le a\exp(Ka)
   =c(\log\log n)(\log n)^\beta=o(\log n).
\]
This gives the required bound on \(w\) also in this case. In both
cases \(b\ge a\to\infty\).

Call a subset \(U\subseteq X\) large if \(|U|\ge e^{-Bb}|X|\). Then
\(w_U\le w+Bb\le\beta\log n\) for large \(n\), so \(U\) is admissible.
By maximality and the fact that \(\Psi'\) is nonincreasing,
\begin{equation}\label{eq:penalty}
 \frac{D(U)}{D(X)}
 \le \exp\bigl(\delta(\Psi(w_U)-\Psi(w))\bigr)
 \le \left(\frac{|X|}{|U|}\right)^{\delta/b}
 \le e^{\delta B}.
\end{equation}

\emph{Deleting one group.}
Give \(T\in\sets{V}{m}\) probability
\[
 \mu(T)=\frac{\phi_X(T)^t}{D(X)}.
\]
This is a probability distribution by \eqref{eq:identity}. For every
nonempty \(U\subseteq X\), set \(Z_U(T)=\phi_U(T)/\phi_X(T)\) on the
support of \(\mu\). There we have
\begin{equation}\label{eq:Z}
 Z_X=1,\qquad
 Z_U=\frac{1}{|U|}\sum_{x\in U}Z_{\{x\}},\qquad
 \E_\mu Z_U^t=\frac{D(U)}{D(X)}.
\end{equation}
Indeed, \(\phi_U(T)\) is the average over \(x\in U\) of the indicator
of \(x\in N(T)^s\), and \(\phi_X(T)=0\) implies \(\phi_U(T)=0\).

Put \(N=|X|\) and \(\theta=\delta/(tb)\). Since
\(N\ge n^{s-\beta/2}\), we have \(N\ge2\) for large \(n\), and we may
assume \(e^{-Bb}\le1/2\) and \(0<\theta\le1\). For any \(x\in X\),
the set \(U'=X\setminus\{x\}\) is large. Using the size-dependent
estimate in \eqref{eq:penalty} gives
\begin{align*}
 \E_\mu Z_{U'}
 &\le(\E_\mu Z_{U'}^t)^{1/t}
 \le\left(1+\frac{1}{N-1}\right)^\theta
 \le 1+\frac{\theta}{N-1},
\end{align*}
where the last inequality follows from concavity. By \eqref{eq:Z},
\(Z_{\{x\}}=N-(N-1)Z_{U'}\). Hence \(\E_\mu Z_{\{x\}}\ge1-\theta\).
Averaging over \(x\in U\) gives
\begin{equation}\label{eq:lowerZ}
 \E_\mu Z_U\ge1-\theta
 \qquad\text{for every nonempty }U\subseteq X.
\end{equation}

\emph{Separate restrictions.}
For large \(U\), since \(t\ge2\), equations \eqref{eq:penalty}
and \eqref{eq:Z} give
\(\E_\mu Z_U^2\le(\E_\mu Z_U^t)^{2/t}\le e^{2\delta B/t}\).
Together with \eqref{eq:lowerZ}, this implies
\begin{align*}
 \E_\mu(Z_U-1)^2
 &\le e^{2\delta B/t}-1+2\theta\\
 &\le \frac{4\delta B}{t}+\frac{2\delta}{tb}
 \le 4\delta B=\frac{1}{25t}.
\end{align*}
Here \(B,b\ge1\) for large \(n\), and \(e^v-1\le2v\) for \(0\le v\le1\).
For any \(t\) large sets \(U_1,\ldots,U_t\), the union bound gives
\[
 \Prob_\mu\bigl(Z_{U_j}<1/2\text{ for some }j\bigr)
 \le 4\sum_{j=1}^t\E_\mu(Z_{U_j}-1)^2\le\frac{4}{25}.
\]
Thus a single \(T\) drawn from \(\mu\) has all \(t\) ratios at least
\(1/2\) with probability at least \(21/25\). Counting witness sets as
in \eqref{eq:identity}, we obtain
\begin{align*}
 \E_{U_1\times\cdots\times U_t}F
 &=\sum_{|T|=m}\prod_{j=1}^t\phi_{U_j}(T)
 =D(X)\E_\mu\prod_{j=1}^t Z_{U_j}\\
 &\ge D(X)\frac{21}{25}\,2^{-t}.
\end{align*}
Since \(D(X)\ge e^{-Ra}\), this proves \eqref{eq:product}.
\end{proof}

\section{Counting assignments and obtaining a copy}

Take \(X,w,b\) as in Lemma~\ref{lem:product}. Choose a group
\(g_j\in X\) independently and uniformly for each \(j\in[q]\),
including isolated indices. Fix an ordering of \(L\). For \(e\in L\)
let \(F_e\) be \(F\) evaluated on the groups indexed by \(e\), in
increasing index order. Say that \(e\) succeeds if \(F_e>0\). Let
\(E_i\) be the event that the first \(i\) hyperedges succeed and write
\(P_i=\Prob(E_i)\).

\begin{lemma}\label{lem:success}
For \(0\le i\le h\), we have \(P_i\ge e^{-z_i b}\).
\end{lemma}

\begin{proof}
The assertion holds for \(i=0\). Suppose it holds for \(i<h\), and let
\(e\) be the next hyperedge. Fix an assignment \(\omega\) of the groups
outside \(e\). If a preceding hyperedge disjoint from \(e\) fails,
there is no completion satisfying \(E_i\). Otherwise, by linearity,
each preceding hyperedge meeting \(e\) restricts only the group at its
unique index \(j\) in \(e\). For each \(j\in e\), intersect all the
corresponding restrictions to obtain \(U_j(\omega)\subseteq X\), using
\(X\) when there are no restrictions. The completions satisfying \(E_i\)
then form exactly \(\prod_{j\in e}U_j(\omega)\).

Let \(v(\omega)=\Prob(E_i\mid\omega)\). If there is no completion,
then \(v(\omega)=0\). Otherwise
\[
 v(\omega)=\prod_{j\in e}\frac{|U_j(\omega)|}{|X|}.
\]
We have
\(\E_\omega v=P_i\), and
\[
 \E_\omega\bigl[v\ind_{\{v<e^{-Bb}\}}\bigr]
 \le e^{-Bb}\le e^{-b}P_i\le P_i/2
\]
since \(B-z_i\ge1\). Whenever \(v\ge e^{-Bb}\), each ratio
\(|U_j(\omega)|/|X|\) is at least \(v\), and the conditional distribution
on the completions is uniform on the product. Lemma~\ref{lem:product}
therefore gives
\[
 \E[\ind_{E_i}F_e\mid\omega]\ge v(\omega)2^{-t-1}e^{-Ra}
 \qquad\text{if }v(\omega)\ge e^{-Bb}.
\]
Average over \(\omega\), using nonnegativity on the discarded assignments.
Since \(F_e\) vanishes when \(e\) fails, H\"older's inequality on the
full assignment space yields
\begin{align*}
 2^{-t-2}e^{-Ra}P_i
 &\le \E[\ind_{E_i}F_e]=\E[\ind_{E_{i+1}}F_e]\\
 &\le P_{i+1}^{1/(m+1)}
       \bigl(\E F_e^{1+1/m}\bigr)^{m/(m+1)}\\
 &\le P_{i+1}^{1/(m+1)}
       \exp\left(\frac{m(Ja+\sigma tw)}{m+1}\right).
\end{align*}
The last step uses \eqref{eq:two} for the unconditional marginal on \(X^t\).
Consequently, with \(C_0=2^{-(t+2)(m+1)}\),
\[
 P_{i+1}\ge C_0\exp\bigl(-(m+1)Ra-m(Ja+\sigma tw)\bigr)P_i^{m+1}
 \ge e^{-z_{i+1}b}.
\]
Indeed, \(a,\sigma w\le b\), and \(C_0\ge e^{-b}\) for large \(n\),
so the final inequality follows from \eqref{eq:recurrence}.
\end{proof}

\subsection{Collisions and conflicts}

Fix an ordering of \(V\). For each successful hyperedge choose its first
\(m\) common neighbours in this order, and for each unsuccessful one
choose none. The choice for \(e\) depends only on the groups on \(e\).
We estimate the probability of each obstruction on the original product
space \(X^q\), without conditioning on \(E_h\).

\paragraph{Repeated bases.}
A prescribed equality of two distinct base positions has probability
at most \(n^{s-1}/|X|=e^w/n\). Within one group this follows by counting
tuples satisfying the equality. For two groups, first expose one of them
and count the choices for the other. The total probability of a repeated
base is \(O(e^w/n)\).

\paragraph{Repeated witnesses.}
The witnesses chosen for one hyperedge are distinct. For \(e\ne f\)
choose \(i\in f\setminus e\) and expose the groups on \(e\). A chosen
witness \(y\) of \(e\) can be used for \(f\) only if the independent group
\(g_i\) lies in \(N(\{y\})^s\). The conditional probability is at most
\[
 \frac{\Delta^s}{|X|}=e^w n^{-s/(2r)}.
\]
There are only a bounded number of choices of \(e,f\) and of the
witness position on \(e\).

\paragraph{Conflicts between different hyperedges.}
Again fix \(e\ne f\) and \(i\in f\setminus e\). Expose all groups except
\(g_i\). This determines all the image edges arising from \(e\), of which
there are at most \(rm\). Fix one of them, \(p\), and a base position on \(f\), with
value \(x\). We bound the probability that a witness \(y\) chosen for
\(f\) gives an edge \(xy\) conflicting with \(p\).

If \(x\) is exposed, there are at most \(k\) candidates \(y\) by the
local bound at \(x\). For each such \(y\), the first coordinate of
\(g_i\) must be a neighbour of \(y\), giving at most \(\Delta\) choices.
If \(x\) is in \(g_i\), choose another group on \(f\), possible since
\(t\ge2\). Its exposed first coordinate has at most \(\Delta\) neighbours
\(y\), and for each \(y\) the local bound at \(y\) leaves at most \(k\)
choices for \(x\). In both cases the conditional probability is at most
\[
 \frac{k\Delta n^{s-1}}{|X|}=ke^w n^{-1/(2r)}.
\]
Summing over the bounded number of choices gives a total probability
\(O(ke^w n^{-1/(2r)})\).

\paragraph{Conflicts within a hyperedge.}
Since incident edges cannot conflict, such a conflict requires distinct
witnesses \(y,z\) and distinct base positions. In particular \(m\ge2\)
and \(r\ge3\). Fix \(e\), an ordered pair \(y,z\), and an ordered pair
of base positions. All \(r\) entries must belong to \(N(\{y,z\})\).
Choose the base at the first position and the \(r-2\) entries outside
the pair. By the local bound at \(z\), at most \(k\) choices of the second
base give an edge to \(z\) conflicting with the edge from the first
base to \(y\). Thus, even ignoring membership in \(X\),
there are at most \(k d_{\{y,z\}}^{r-1}\) such lists.

The \(t\) groups on \(e\) are uniform on the \(|X|^t\) possible lists.
Summing over ordered witnesses counts each unordered pair twice.
By \eqref{eq:holder} and \eqref{eq:moment}, the probability of any
such conflict is at most
\begin{align*}
 \frac{2hr(r-1)k}{|X|^t}\sum_{|T|=2}d_T^{r-1}
 &\le \frac{2hr(r-1)k}{|X|^t}\,n^{2/r}S_2^{1-1/r}\\
 &\ll k e^{ra+tw}n^{-1+2/r}.
\end{align*}

\subsection{Completion of the proof}

Since \(w\le(\beta/2)\log n\) and \(e^a=k=n^{o(1)}\), the four
probabilities above are each bounded by \(n^{-\gamma+o(1)}\), with
respective values of \(\gamma\) given by
\[
 1-\frac{\beta}{2},\qquad
 \frac{s}{2r}-\frac{\beta}{2},\qquad
 \frac{1}{2r}-\frac{\beta}{2},\qquad
 1-\frac{2}{r}-\frac{t\beta}{2}.
\]
The first three are positive since \(\beta/2=1/(8rt)\). The last is
needed only for \(r\ge3\), when it equals \(1-17/(8r)>0\). In particular,
for \(r=2\) there is just one witness per hyperedge and the last event
is empty. If \(h=1\), both comparisons between hyperedges are vacuous.

By Lemma~\ref{lem:product}, \(z_h b=o(\log n)\), so the sum of all
error probabilities is \(o(e^{-z_h b})\). Lemma~\ref{lem:success}
therefore gives an assignment in \(E_h\) avoiding every error. Map
\((i,j)\) to the \(j\)-th coordinate of \(g_i\) and \((e,\ell)\) to the
\(\ell\)-th chosen witness for \(e\). These maps are injective within
each class, and the bipartition separates their images. Every required
edge is present by the choice of common neighbours. The two conflict
estimates cover every pair of image edges, so this is a conflict-free
copy of \(H\), a contradiction.

Choose an integer \(n_0\ge\max\{4,sq+mh\}\) for which all preceding
estimates hold whenever \(n\ge n_0\). Set
\[
 C=\max\left\{6,\ \max_{3\le n<n_0}
           \binom n2 n^{-2+1/r}\exp(cf_m(n))\right\},
\]
where the inner maximum is over integers. For \(3\le n<n_0\) the
threshold is at least \(\binom n2\). This proves
Theorem~\ref{thm:conflict} for every \(n\ge3\). Taking the empty
conflict relation and using
\(\exp(-c\log\log n)=(\log n)^{-c}\) proves Theorem~\ref{thm:main}.
\hfill\(\square\)

\section{Discussion}

The distinction between the two rates comes from the cost of restricting
the groups. When \(m+1<r\), the factor \(n^{-1+(m+1)/r}\) in
\eqref{eq:restricted} offsets the loss \(e^{tw_U}\) throughout the range
of families used in the proof. At \(m+1=r\) the power of \(n\) disappears.
The logarithmic choice of \(\Psi\) in this case keeps the restrictions
admissible, at the cost of a weaker saving. It would be interesting to
obtain the first rate of Theorem~\ref{thm:main} also at \(m=r-1\).
Both rates decay more slowly than \(n^{-\eps}\) for every fixed
\(\eps>0\). A fixed power saving for the full family would go further, as
predicted by the conjecture of Conlon and Lee.

\paragraph{Provenance.}
The proof notes on which this article is based attribute the ordinary
extremal bound to the first assertion of Theorem~2 of an earlier
manuscript. The identity and circulation history of that manuscript
remain unverified. We make no claim of priority or independent discovery.

\section*{Acknowledgments}

\paragraph{Data availability.}
The proof is self-contained. No external datasets or computational
certificates are required to verify the results.

\paragraph{Competing interests.}
\emph{[Declaration to be supplied by the author before submission.]}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}